\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{006}
\newcommand{\PLversion}{1.0.5}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Nut Graphs of Order 19n with Two Vertex Orbits and Three Edge Orbits},pdfauthor={Troy Valiyaparampil},
  pdfsubject={A triangle and a rook fibre on an odd cycle give nut graphs of order 19n with two vertex and three edge orbits.},
  pdfkeywords={nut graphs, adjacency kernel, graph automorphisms, vertex orbits, edge orbits, MSC 05C50, 05C25, 05C76}}
\newcommand{\Z}{\mathbb Z}
\title{Nut Graphs of Order \(19n\) with\\Two Vertex Orbits and Three Edge Orbits}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
For every odd integer \(n\ge3\), we construct a nut graph on \(19n\)
vertices with exactly two vertex orbits and three edge orbits under
its full automorphism group. The construction uses an odd cycle with
\(K_3\) and the \(4\)-by-\(4\) rook graph as the two fibres in the
framework of Rozman and \v{S}parl. We give a direct proof of the real
kernel, which is generated by the vector with entries \(-4\) and \(1\)
on the two layers. The family supplies examples for fifteen orders
listed in their Table~5. The construction and the orbit counts are
formalized in Lean.
\end{abstract}
\PLsubjects{nut graphs, adjacency kernel, graph automorphisms, vertex orbits, edge orbits}{05C50, 05C25, 05C76}

\section{The construction}

A nut graph is a finite simple graph whose real adjacency kernel is
one-dimensional and generated by a vector with no zero entry. Write
\(o_v(G)\) and \(o_e(G)\) for the numbers of orbits of the full
automorphism group on vertices and undirected edges, respectively.
Vertices (or edges) share an orbit if some symmetry takes one to the other.
Ba\v{s}i\'c, Fowler and Pisanski conjecture that for every nonprime order
\(m\ge9\) there is a nut graph with \((o_v,o_e)=(2,3)\)
\cite[Conjecture~24]{bfp}. Rozman and \v{S}parl give an orbital construction
and sufficient conditions for nut graphs of this type
\cite[Construction~6, Proposition~7 and Theorem~10]{rs}.
They explicitly suggest using more general fibre graphs in
\cite[Section~5]{rs}. We take the two fibres to be \(K_3\) and
\(K_4\square K_4\).

Let \(R=K_4\square K_4\), with its vertices labelled by ordered pairs
from \(\{1,2,3,4\}^2\); adjacency means agreeing in exactly one
coordinate. Put a copy of the labels of \(K_3\) and a copy of the
labels of \(R\) over each \(i\in\Z/n\Z\). The sets of each kind of
label across all indices form the two layers. Between consecutive
indices \(i,i+1\), join two labels of the same layer precisely when
they are adjacent in the corresponding fibre graph. At each index,
join every \(K_3\) label to every \(R\) label. These are all the edges.

\begin{theorem}\label{thm:family}
For every odd integer \(n\ge3\), this graph is a nut graph of order
\(19n\) with \(o_v=2\) and \(o_e=3\).
\end{theorem}

The choice \(3+16=19\) gives every vertex four rook neighbours per
triangle neighbour. Hence the weights \(1\) and \(-4\) in
Figure~\ref{fig:fibres} make both neighbour sums vanish.

\smallskip\noindent
\begin{minipage}{\linewidth}\centering\small
\setlength{\unitlength}{1pt}
% The columns of each panel are the consecutive indices 2, 0, 1.
\newcommand{\emptypt}[2]{\put(#1,#2){\circle{2.8}}}
\newcommand{\neighbour}[2]{\PLdot{#1}{#2}{sea}{4.4}}
\newcommand{\centrept}[2]{\PLdot{#1}{#2}{hot}{6}\put(#1,#2){\circle{8}}}
\newcommand{\rookrow}[3]{#3{#1}{#2}\put(8,0){#3{#1}{#2}}\put(16,0){#3{#1}{#2}}\put(24,0){#3{#1}{#2}}}
\newcommand{\field}[1]{\rookrow{0}{0}{#1}\rookrow{0}{8}{#1}\rookrow{0}{16}{#1}\rookrow{0}{24}{#1}}
\newcommand{\crossfield}{\emptypt{0}{24}\neighbour{8}{24}\neighbour{16}{24}\neighbour{24}{24}%
  \neighbour{0}{16}\neighbour{0}{8}\neighbour{0}{0}%
  \multiput(8,0)(8,0){3}{\multiput(0,0)(0,8){3}{\circle{2.8}}}}
\newcommand{\trow}[2]{#1{0}{0}#2{12}{0}#2{24}{0}}
\begin{picture}(440,105)
\PLat{103}{97}{Triangle vertex at \(0\)}
\PLat{337}{97}{Rook vertex \((1,1)\) at \(0\)}
\PLbar{219}{3}{1}{99}{ice}
\multiput(0,0)(234,0){2}{%
\PLat{52}{81}{\(2\)}\PLat{103}{81}{\(0\)}\PLat{154}{81}{\(1\)}
\PLat{16}{65}{\(K_3\)}\PLat{16}{36}{\(R\)}}
\put(40,65){\trow{\emptypt}{\neighbour}}\put(91,65){\trow{\centrept}{\emptypt}}\put(142,65){\trow{\emptypt}{\neighbour}}
\put(40,24){\field{\emptypt}}\put(91,24){\field{\neighbour}}\put(142,24){\field{\emptypt}}
\put(274,65){\trow{\emptypt}{\emptypt}}\put(325,65){\trow{\neighbour}{\neighbour}}\put(376,65){\trow{\emptypt}{\emptypt}}
\put(274,24){\crossfield}\put(325,24){\field{\emptypt}\centrept{0}{24}}\put(376,24){\crossfield}
\PLat{103}{6}{\(4(-4)+16=0\)}\PLat{337}{6}{\(12+3(-4)=0\)}
\end{picture}
\figtitle{fig:fibres}{The \(57\) vertices for \(n=3\), by index. Teal dots are neighbours of the ringed vertex.}
\end{minipage}
\section{Kernel and automorphism orbits}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
The order is \(n(3+16)=19n\). Let \(C\) be the odd-cycle adjacency
operator, so \((Cw)_i=w_{i-1}+w_{i+1}\). It acts componentwise on
vectors with fibre coordinates. If \(Cw=0\), then \(w_{i+2}=-w_i\).
After \(n\) steps of size two we return to \(i\) with the sign reversed,
so \(C\) is injective.

Write a real kernel vector as \(x_i\) on the three labels and \(y_i\)
on the sixteen labels at each index. With \(A_H\) the adjacency matrix
of \(H\) and \(\mathbf 1\) the all-ones vector of the relevant size,
the two adjacency equations are
\[
 A_{K_3}(Cx)_i+\Bigl(\sum_b y_i(b)\Bigr)\mathbf 1=0,\qquad
 A_R(Cy)_i+\Bigl(\sum_a x_i(a)\Bigr)\mathbf 1=0.
\]
On constant vectors \(A_{K_3}\) acts by \(2\), and on the zero-sum
subspace it acts by \(-1\). On the rook fibre,
\[
 A_R=(J_4-I_4)\otimes I_4+I_4\otimes(J_4-I_4),
\]
where \(J_4\) is the all-ones matrix and \(I_4\) is the identity.
In each coordinate, \(J_4-I_4\) acts by \(3\) on constants and by
\(-1\) on zero-sum vectors. Taking tensor products of the two
decompositions gives rook eigenvalues \(6,2,-2\) of multiplicities
\(1,6,9\). Both fibre adjacency operators are invertible and act by
a nonzero scalar on constants. Thus \((Cx)_i\) and \((Cy)_i\) are
constant within their fibres. Apply the injectivity of \(C\) to the
difference of any two coordinate sequences in a layer. It follows
that \(x_i\) and \(y_i\) themselves are constant within each fibre.

Write \(a_i,b_i\) for the two values at index \(i\). To compute a
neighbour sum at a triangle label, count the two other triangle labels
at each adjacent index and all sixteen rook labels at \(i\). At the
rook label \((1,1)\), each adjacent index supplies three neighbours in
its row and three in its column. The three triangle labels at \(i\)
supply the rest. Thus the kernel equations read
\[
 2Ca+16b=0,\qquad 6Cb+3a=0.
\]
Assigning \(-4\) to every triangle label and \(1\) to every rook label
gives neighbour sums \(4(-4)+16=0\) and \(12+3(-4)=0\), respectively.
Eliminating \(a\) gives \(C^2 b=4b\), or
\(b_{i-2}+b_{i+2}=2b_i\). The differences \(b_{i+2}-b_i\) are
constant along steps of size two. Their sum around that cycle is
zero, and size two generates \(\Z/n\Z\) because \(n\) is odd.
Thus \(b_i=c\) for all \(i\), and \(a_i=-4c\). The vector above therefore generates the kernel and has full support.

The neighbourhood counts give degrees \(4+16=20\) in the triangle
layer and \(12+3=15\) in the rook layer. Hence every automorphism
preserves both layers. It also preserves the three edge types specified
by the layers of the two endpoints.

The dihedral action on the indices is transitive on vertices and on
ordered adjacent pairs of the cycle. Independently of that action,
we may permute the \(K_3\) labels in every fibre by the same permutation,
and act uniformly on the rook labels by independent coordinate
permutations and by interchange of the two coordinates. These
actions preserve the given adjacencies. They are transitive within
each vertex layer and, on the corresponding fibres, on ordered
adjacent pairs of labels. In the rook case a coordinate interchange
aligns the agreeing coordinates and the permutations then map
the equal pair and the distinct pair to their prescribed targets.
Thus each of the two edge types within a layer is transitive. For a
cross-layer edge, a rotation moves its index and the independent
label actions can send both endpoints to any desired labels at the
target index. All three edge types, and both vertex layers, are
nonempty. This proves the claimed orbit counts for the full group.
\end{proof}

\section{Orders from Table 5 and scope}

\begin{corollary}\label{cor:orders}
There are nut graphs with \((o_v,o_e)=(2,3)\) at the following orders
from Rozman and \v{S}parl's Table~5:
\[
\begin{gathered}
 4313,\ 5377,\ 9101,\ 9557,\ 11153,\ 11761,\ 23237,\ 42617,\\
 45581,\ 69521,\ 72257,\ 81377,\ 110333,\ 114817,\ 145217.
\end{gathered}
\]
\end{corollary}

\begin{proof}
These are exactly the entries of Table~5 divisible by \(19\)
\cite[Table~5]{rs}. Each is odd and its quotient by \(19\) is
at least three, so Theorem~\ref{thm:family} applies.
\end{proof}

\section*{Related work}
The table records orders left over after three particular families
in the cited paper. The graph above is an instance of the authors'
Construction~6 (Construction~3.3 in arXiv v2). In their notation the two base graphs are \(C_n\),
the cross-layer orbital is diagonal, and the fibre graphs are \(K_3\)
and \(K_4\square K_4\). Theorem~10 in the journal version (Theorem~3.7
in arXiv v2) also certifies the nut property for this choice. The base cycle
is connected, the cycle and both
fibres are nonsingular, and the product of the internal valences,
\(4\cdot12\), equals the product \(16\cdot3\) of the cross-layer
valences. The historical priority of this specific choice and its
\(19n\) family remains undetermined. \section*{Concluding remarks}
The local balance in Figure~\ref{fig:fibres} gives a kernel vector at every
odd length. Oddness enters the uniqueness proof when the two-step
recurrence has to visit every index. The construction covers only part
of Conjecture~24. The order \(2839=17\cdot167\)
lies outside this family.

\section*{Verification}

Lean~4.36.0 checks five contracts covering the family in
Theorem~\ref{thm:family}, the fifteen orders in
Corollary~\ref{cor:orders}, the real kernel of the explicit graph,
and its two full automorphism orbit counts. The formal proof uses the
row and column sums of the rook fibre to show that a constant output
forces a constant input. It then uses the same two-step recurrences
on the odd cycle. The separate \texttt{check\_examples.py} implements
the adjacency, tests the kernel generator, checks rank modulo \(101\),
and enumerates the orbits of explicit automorphisms at
\(n=3,5,7,9,11\).

The \href{https://github.com/troytsv/project-lemma/tree/nut-graphs-order-19n-v1.0.5/problems/006-nut-graphs-order-19n}{tagged source} includes the five contracts and replay instructions.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/nut-graphs-order-19n-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex helped select the problem, tested constructions, developed the proof, wrote the Lean formalization and drafted the paper.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}